\documentclass[11pt]{article}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{external}[theorem]{External theorem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{\mathcal A}
\newcommand{\R}{\mathcal R}
\newcommand{\GE}{\operatorname{GE}_2}
\newcommand{\GL}{\operatorname{GL}_2}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\ini}{\operatorname{in}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\title{Wild coordinates and simultaneous tame completion\\
in the free associative algebra of rank three}
\hypersetup{pdfauthor={Ren Hu, Pan Lian, and Yunbo Tian}}
\newcommand{\manuscriptauthors}{%
	\begin{minipage}{0.94\textwidth}
		\centering
		{\large Ren Hu\textsuperscript{1}, Pan Lian\textsuperscript{2,*},
			and Yunbo Tian\textsuperscript{3}\par}
		\medskip
		\footnotesize\raggedright
		\textsuperscript{1}School of Computing and Information Technology, Great Bay University,
		University Road No. 16, Dongguan 523000, China; and Tsinghua Shenzhen
		International Graduate School, Tsinghua University, Xili Road University Town
		of Shenzhen, Shenzhen 518055, China,
		e-mail: \href{mailto:renhu@gbu.edu.cn}{renhu@gbu.edu.cn}\par
		\smallskip
		\textsuperscript{2}School of Mathematical Sciences, Tianjin Normal University,
		Binshui Road No.393, Tianjin 300387, China,
		e-mail: \href{mailto:panlian@tjnu.edu.cn}{panlian@tjnu.edu.cn}\par
		\smallskip
		\textsuperscript{3}School of Mathematics and Statistics, Linyi University, Linyi 276000, China,
		e-mail: \href{mailto:tianyunbobo@163.com}{tianyunbobo@163.com}\par
		\smallskip
		\textsuperscript{*}Corresponding author: Pan Lian
	\end{minipage}%
}
\author{\manuscriptauthors}
\begin{document}
\maketitle

\begin{abstract}
Let \(K\) be a field of characteristic zero. We prove that if two entries of a free basis of \(K\langle x,y,z\rangle\) separately occur in tame bases, then the given basis is tame. More precisely, an automorphism fixing \(z\) with one tame moving coordinate factors into elementary automorphisms each fixing \(z\). The proof first rules out certain initial forms of a tame coordinate by induction on a word of elementary automorphisms. A derivation with a free marker supplies the induction step. A second weight converts the exclusion into an elementary matrix completion criterion. Applying the fixed-variable factorization of Belov-Kanel and Yu gives the result for arbitrary automorphisms. The initial-form argument alone proves wildness of both moving coordinates of every generalized Anick map with a parameter of positive degree in \(xz-zy\).
\end{abstract}

\section{Questions and results}\label{sec:intro}

Write \(\A=K\langle s,u,v\rangle\) for the free unital associative algebra on three letters over a field \(K\) of characteristic zero. All algebra maps are unital and fix \(K\) pointwise. A free basis is an ordered triple of images of the generators under an automorphism. We compose maps by \((\phi\psi)(f)=\phi(\psi(f))\). An elementary automorphism fixes two generators and replaces the third by a nonzero scalar multiple of itself plus a polynomial in the fixed generators. The tame group \(\mathcal T\) consists of finite products of these maps. It contains the affine group by linear elimination and translations.

A \emph{coordinate} is an entry of a free basis. It is \emph{tame} if it occurs in at least one tame basis. A coordinate or automorphism which is not tame is called \emph{wild}. Source permutations allow us to prescribe the position of a tame coordinate. Left composition by a tame automorphism preserves both coordinate and automorphism tameness in both directions.

For a generator \(s\), let \(G_s\) be its stabilizer in \(\Aut_K(\A)\) and let \(E_s\) be generated by the elementary automorphisms fixing \(s\). We call elements of \(E_s\) \emph{relatively tame}. In the definition of an ordinary tame coordinate the witnessing automorphism may move \(s\), even if the coordinate under consideration also occurs in a basis fixing \(s\).

\begin{theorem}[Fixed-variable transfer]\label{thm:main}
Suppose \(\phi\in G_s\). If at least one of \(\phi(u)\) and \(\phi(v)\) is an ordinary tame coordinate, then \(\phi\in E_s\). Consequently
\[
                        \mathcal T\cap G_s=E_s .
\]
\end{theorem}

\begin{theorem}[Simultaneous completion]\label{thm:simultaneous}
Suppose that \(P,Q\) occur at distinct positions of a free basis. If each separately has a tame witness, every free basis containing both is tame. Equivalently, every wild automorphism of \(\A\) has at least two wild coordinates.
\end{theorem}
\begin{proof}[Deduction from Theorem~\ref{thm:main}]
Reorder the given basis so that it is the image of \((s,u,v)\) under a map \(\Phi\) with \(\Phi(s)=P,\ \Phi(v)=Q\). Choose \(\sigma,\rho\in\mathcal T\) with \(\sigma(s)=P,\ \rho(v)=Q\). Then \(\sigma^{-1}\Phi\) fixes \(s\), and its \(v\)-image is witnessed by \(\sigma^{-1}\rho\). Theorem~\ref{thm:main} gives \(\sigma^{-1}\Phi\in E_s\). Restoring \(\sigma\) and the permutation proves the assertion. The equivalent statement is its contrapositive.
\end{proof}

\subsection{Relation to the questions of Drensky and Yu} In the notation of the original paper \cite{DY2006} set \((u,v,s)=(x,y,z)\). In this order write
\[
 \Delta=xz-zy,\qquad
 \sigma_h=(x+z h(\Delta,z),\ y+h(\Delta,z)z,\ z)
 \quad\bigl(h\in K\langle X,z\rangle\bigr).
\]
The two increments preserve \(\Delta\), so \(\sigma_{-h}\) is the inverse. The classical Anick example has \(h(X,z)=X\). The strong Anick conjecture, stated and answered in \cite[Conjecture 2 and Theorem 2]{DY2006}, concerns existence of wild coordinates and the two moving coordinates of this example. The three further questions in that paper are as follows.
\begin{enumerate}
\item For \(h(X,z)=X^m\), \(m>1\), are both moving coordinates wild?
\item Does every wild automorphism fixing \(z\) have both its other coordinates wild?
\item Does every wild automorphism have at least two wild coordinates?
\end{enumerate}
These are Problems 1--3 of \cite{DY2006} and Problems 2--4 of \cite{DY2007}. Theorem~\ref{thm:main} answers the second and Theorem~\ref{thm:simultaneous} the third. We give a direct answer to the first with the following more general statement.

\begin{theorem}[Generalized Anick family]\label{thm:family}
For every \(h\) of positive \(X\)-degree, both moving coordinates of \(\sigma_h\) are ordinary wild coordinates.
\end{theorem}

The family itself is classical \cite[Example~2.13]{DY2007}. The distinction between a wild map and its individual entries already appears in \cite[Theorem~2.15 and Problem~2]{DY2007}. Relative wildness of the family and the recognition of relative coordinates are treated in \cite[Section~2]{DYTame2007}. The first-part criterion of \cite[Theorem~2.9]{DY2007} gives a related route when a suitable linear part is visible. Section~\ref{sec:examples} spells out its connection with the power family. Our proof uses the entire leading component and does not invoke a specialization theorem for tame Jacobian matrices.

\subsection{Proof strategy and dependencies} The main difficulty is that the two witnesses in Theorem~\ref{thm:simultaneous} need not share any elementary factors. We argue first with an arbitrary tame coordinate in a fixed ambient basis. Given a particular obstruction on its highest terms, we show that the obstruction passes to another coordinate witnessed by a strictly shorter word. The shorter coordinate is allowed to change. This is what makes it possible to treat words whose intermediate factors move all three letters.

The argument proceeds in two stages.
\begin{enumerate}
\item Sections~\ref{sec:slots}--\ref{sec:rows} prove that a polynomial operator row detected in the leading component of a tame coordinate must admit an elementary completion. The only structural input in this stage is the associative Freiheitssatz, stated in Theorem~\ref{thm:freiheit}. The applications in Section~\ref{sec:examples} already follow at this stage.
\item Section~\ref{sec:factor} uses a second external structural input, stated explicitly in Theorem~\ref{thm:external}. We derive the polynomial form we need, compute the leading component of a specified coordinate and recover the original automorphism. The induction here decreases the number of nonlinear factors of that representation.
\end{enumerate}
No computations with bounded degrees, extra free variables in a tame completion, or assumptions on an auxiliary fixed-axis subgroup are used. The auxiliary marker below records positions of letters in polynomial identities.

\section{Words, coefficients and derivations}\label{sec:slots}

\subsection{Coefficient spaces}

For a word \(w\), write \(|w|_a\) for its number of occurrences of \(a\). The active degree of a nonzero polynomial is the maximum of \(|w|_u+|w|_v\) over the words with nonzero coefficient. Its highest active component is denoted by \(B^+\) for a polynomial \(B\). All degrees of zero are \(-\infty\). A homogeneous component always includes every word of the indicated degree.

Let \(S,T\) act on a polynomial \(p\) by \(Sp=sp\) and \(Tp=ps\). These operations commute by associativity. Thus \(\R=K[S,T]\) acts linearly and
\[
    \Big(\sum a_{ij} S^i T^j\Big)p=\sum a_{ij}s^i p s^j .
\]
On \(K[s]\) this action factors through \(S=T=s\). On words containing an active letter, the two ends are independent. For a nonzero row \(r=(a,b)\in\R^2\), put
\[
             c_r=au+bv,\qquad r^\perp=(b,-a)^{\mathsf t}.
\]
We call \(r\) primitive if its entries are relatively prime, and unimodular if they generate the unit ideal. For example, \((T,-S)\) is primitive and is not unimodular. An operator is applied to its entire argument. In particular \(a(c_r^2)\) means multiplication on the two ends of \(c_r^2\).

For \(n\ge 1\) put \(R_n=K[s_0,\ldots,s_n]\). For each word \(\ell=\ell_1\cdots\ell_n\) in the two active letters there is a copy of \(R_n\) in the vector space of active degree \(n\), by the linear identification
\[
       s_0^{i_0}\cdots s_n^{i_n}
       \ \longleftrightarrow\
       s^{i_0}\ell_1s^{i_1}\cdots\ell_n s^{i_n}.
\]
Every free word occurs exactly once. The tuple of coefficient polynomials for all \(\ell\) therefore determines the full layer. Multiplication concatenates the active words and adds the exponents in the two slots that meet. For instance, the coefficient at the active word \(uv\) in \(c_r s c_r\) is \(a(s_0,s_1)s_1 b(s_1,s_2)\).

\begin{lemma}[Slot substitution]\label{lem:slots}
For \(F(s,X)\in K\langle s,X\rangle\) homogeneous of \(X\)-degree \(n>0\) with coefficient polynomial \(H\in R_n\), the coefficient at \(\ell\) in \(F(s,c_r)\) is
\begin{equation}\label{eq:slots}
 H(s_0,\ldots,s_n)\prod_{j=1}^n r_{\ell_j}(s_{j-1},s_j),
 \qquad r_u=a,\quad r_v=b .
\end{equation}
The substitution \(X\mapsto c_r\), fixing \(s\), is injective and takes \(X\)-degree to active degree. If \(r\) is primitive and all the expressions in \eqref{eq:slots} are polynomial for some \(H\in\operatorname{Frac}(R_n)\), then \(H\in R_n\).
\end{lemma}
\begin{proof}
The coefficient formula follows by the concatenation rule. If \(H\ne0\), take the same nonzero row entry in every position. Each factor is nonzero because the two variables in a position are distinct. Their product in \(R_n\) is nonzero. Different active degrees are disjoint, and degree zero is unchanged. For the last assertion take any irreducible polynomial \(p\) in \(R_n\). In any position at least one of the two entries is not divisible by \(p\). Indeed coprimeness persists on adjoining independent indeterminates, by taking degrees in the added variables in a proposed factorization. Choose such an entry separately in every position. The resulting product cannot cancel \(p\) in a reduced denominator of \(H\). Unique factorization proves the claim.
\end{proof}

\subsection{A derivation with a free marker}

Work temporarily in \(\widehat\A=K\langle s,u,v,t\rangle\). A marker expression is a polynomial homogeneous of degree one in \(t\), or zero. It is a finite sum of words \(AtB\) with \(A,B\) unmarked. Write \(D[H]\) for substitution of \(H\) for the marker in \(D\). A derivation is a \(K\)-linear map satisfying the Leibniz rule. Its values on the letters determine it uniquely by replacing one letter at a time in each word. In particular, \(\partial_XF[\eta]\) replaces each occurrence of \(X\) in turn by a fresh marker \(\eta\) and adds the results.

\begin{lemma}[Faithful substitution of a marker]\label{lem:marker}
If \(D,H\) are nonzero marker expressions, then \(D[H]\ne0\). The derivative \(\partial_X F[\eta]\) is nonzero whenever \(X\) occurs in \(F\).
\end{lemma}
\begin{proof}
In the basis of pairs of words corresponding to \(AtB\), substitution multiplies pairs by \((A,B)(C,D')=(AC,D'B)\). Use the lexicographic order on pairs, ordering each word first by length and then lexicographically. This order is strictly preserved by multiplication on either side. Hence the two greatest pairs have a uniquely greatest product with nonzero coefficient. For the derivative, replacing the marker by \(X\) and recording its position recovers the original word and the chosen occurrence.
\end{proof}

\begin{lemma}\label{lem:kernel}
Let \(r=(a,b)\) be primitive. A derivation \(\delta\) on the marked algebra killing \(s,t,c_r\), nonzero and linear in the marker on the original letters, has kernel on \(\A\) exactly \(K\langle s,c_r\rangle\).
\end{lemma}
\begin{proof}
The equation \(a\delta(u)+b\delta(v)=0\) gives \((\delta(u),\delta(v))=(bH,-aH)\) for a nonzero linear marker expression \(H\). Indeed the one-marker space is free over \(\R\), with basis the words obtained by stripping exterior runs of \(s\). Solve the scalar equation for each basis coefficient by coprimeness. By injectivity of marker substitution it suffices to use \(H=t\).

For this simplified derivation the marker replaces a single active letter and every remaining letter stays in its position. In positive active degree \(n\), the marked output identifies which one of the \(n\) slots was differentiated. In position \(j\), for fixed other letters, membership in the kernel implies that the two coefficients of the input satisfy
\[
 b(s_{j-1},s_j) C_u=a(s_{j-1},s_j) C_v .
\]
Over the fraction field of the slot ring this forces the full array to have form \eqref{eq:slots}. Fix one nonzero row entry in each slot and recover the other entries by changing one position at a time. This also treats a zero row component. By Lemma~\ref{lem:slots} the common multiplier is polynomial. Decoding it gives a polynomial in \(s,c_r\). Different positive degrees cannot cancel and degree zero is \(K[s]\). The reverse inclusion follows from the defining equalities.
\end{proof}

\subsection{Rigidity at the origin}

A derivation \(\delta\) is locally nilpotent if for each \(P\) some iterate \(\delta^m(P)\) is zero. The sum \(\exp(\delta)(P)=\sum_{j\ge0}\delta^j(P)/j!\) is then finite. The iterated Leibniz formula, obtained by induction, gives
\[
 \delta^n(PQ)=\sum_{j=0}^n\binom nj\delta^j(P)\delta^{n-j}(Q).
\]
Thus the exponential is multiplicative. The binomial formula for the composition with \(\exp(-\delta)\) gives the identity. We will use the following ideal theorem once.

\begin{external}[Associative Freiheitssatz]\label{thm:freiheit}
In a free associative algebra in finitely many letters over a field of characteristic zero, if \(f\) involves one specified letter, the two-sided ideal \((f)\) meets the subalgebra generated by the other letters only in zero.
\end{external}
This is the Freiheitssatz of Makar-Limanov \cite[Section~5, p.~134]{MLFreiheit1985}.

\begin{lemma}[Rigidity at a common origin]\label{lem:origin}
Suppose \(a,b\) are not both zero and \(a(0,0)=b(0,0)=0\). Let \(c=c_r\), and let \(\delta\) be a locally nilpotent derivation on \(K\langle s,u,v,t\rangle\) killing \(t\) and sending \(s,u,v\) to expressions linear in \(t\), allowing zero. If \(\delta(F(s,c))=0\) for a nonzero free polynomial \(F\) each of whose words contains its second letter, then \(\delta(s)=\delta(c)=0\).
\end{lemma}
\begin{proof}
Write \(\psi=\exp(\delta)\), an automorphism with inverse \(\exp(-\delta)\). Use primes for its images evaluated afterwards at \(s=0\), leaving \(u,v,t\) free. Suppose \(W=\delta(s)|_{s=0}\ne0\). This evaluation is made only after the exponential has been formed. No action on a quotient by \((s)\) has yet been assumed. Each nonzero differentiation of a marker-homogeneous input increases marker degree by one. Thus \(s',u',v'\) have lowest marker layers \(W,u,v\) of degrees \(1,0,0\), respectively. Let \(h\ge1\) be the least total degree present in \(a,b\) together. With \(a_h,b_h\) their homogeneous parts of degree \(h\), the layer of \(c'\) of marker degree \(h\) is
\[
             C=a_h(W_L,W_R)u+b_h(W_L,W_R)v .
\]
Here the two operators multiply by \(W\) on the left and right.

The three elements \(W,u,v\) freely generate. In fact the leading word of \(W\) in degree-lexicographic order has exactly one marker. In any concatenation each marker locates its whole copy of that word by its fixed offset, and all remaining letters decode individually. Hence distinct formal words give distinct leading words. In the free letters \(W,u,v\) the slot calculation \eqref{eq:slots} shows that \(W,C\) freely generate as well. In particular \(C\ne0\). The lowest marker layer of \(F(s',c')\) is the nonzero least-weight part of \(F\), for weights \(1,h\), evaluated at \(W,C\). But \(\psi(F(s,c))=F(s,c)\) gives \(F(s',c')=F(0,0)=0\), a contradiction.

It follows that \(\delta(s)\in(s)\). Therefore \(\psi\) and its inverse preserve the two-sided ideal \((s)\). In particular \(s\in(\psi(s))\). If any of \(u,v,t\) occurred in \(\psi(s)\), Theorem~\ref{thm:freiheit} for that letter would exclude \(s\) from the ideal. Hence \(\psi(s)\in K[s]\). Since \(\psi\) is the identity modulo the marker, \(\psi(s)=s\). Its one-marker layer gives \(\delta(s)=0\). Finally \(\delta(F(s,c))=(\partial_2 F)(s,c)[\delta(c)]\). The derivative with a fresh marker is nonzero even after evaluation at \(s,c\), since \(s,c\) freely generate and the marker is free. Lemma~\ref{lem:marker} proves \(\delta(c)=0\).
\end{proof}

\section{Propagation through an unrestricted elementary word}\label{sec:rows}

Fix nonnegative integers \(i,j\). Order bidegrees lexicographically and assign
\[
      s:(0,1),\quad u:(1,i),\quad v:(1,j),\quad t:(0,0).
\]
Write \(\ini_{i,j}\) for the sum of \emph{all} terms at the largest bidegree. The first degree is the active degree, regardless of \(i,j\).

\begin{proposition}[Propagation in a coordinate plane]\label{prop:plane}
Let \(r=(a,b)\) be primitive with both entries vanishing at \((0,0)\). Let \(\Pi\) be the subalgebra generated by two members of any free basis of \(\A\). If some \(B\in\Pi\) of positive active degree has \(\ini_{i,j}B\in K\langle s,c_r\rangle\), then \(\ini_{i,j}C\in K\langle s,c_r\rangle\) for every nonzero \(C\in\Pi\).
\end{proposition}
\begin{proof}
Choose a basis \(X,Y,Z\) with \(\Pi=K\langle X,Y\rangle\). The derivation \(\mathscr D\) killing \(X,Y,t\) and sending \(Z\) to \(t\) is locally nilpotent by counting copies of \(Z\). Its values on the original letters are linear in the marker. Let \(\Delta\in\mathbb Z^2\) be the largest of the shifts
\[
   \operatorname{wt}(w)-\operatorname{wt}(x)
   \quad(x\in\{s,u,v\},\ w\in\operatorname{supp}\mathscr D(x)).
\]
Keep just the summands with this shift on each generator and kill \(t\), obtaining a nonzero derivation \(\delta\). On a bihomogeneous input of bidegree \(\gamma\), the component of \(\mathscr D^k\) at \(\gamma+k\Delta\) is \(\delta^k\), since using a smaller shift even once gives strictly lower bidegree. Thus \(\delta\) is locally nilpotent, including when \(\Delta\) is negative. The same maximal-shift argument gives \(\delta(\ini_{i,j}C)=0\) for nonzero \(C\in\Pi\), since every lower bidegree of \(C\), even with shift \(\Delta\), falls strictly below the bidegree in question.

By \eqref{eq:slots}, the positive initial form of \(B\) can be written \(F(s,c_r)\) with a positive, fixed number of copies of the second argument in every word of \(F\). No components of other active degrees can cancel into it. Lemma~\ref{lem:origin} gives \(\delta(s)=\delta(c_r)=0\), so Lemma~\ref{lem:kernel} puts all the indicated initial forms in the same algebra.
\end{proof}

\begin{theorem}[Weighted exclusion]\label{thm:weighted}
For the row and weights of Proposition~\ref{prop:plane}, no tame coordinate \(B\) of positive active degree satisfies \(\ini_{i,j} B\in K\langle s,c_r\rangle\).
\end{theorem}
\begin{proof}
Induct on the number of elementary entries in an expression \(B=W(\ell)\), where \(\ell\) is any nonconstant affine form. For an empty word, a positive initial form is a nonzero scalar linear combination of \(u,v\). Every positive component in \(K\langle s,c_r\rangle\) vanishes at \(s=0\), which excludes it.

Write \(W=W'e\) with \(e\) elementary. Its two unchanged generators span a linear plane \(E\). Choose \(h\in E\) linearly independent of the linear part of \(\ell\), with \(W'(h)\notin K[s]\). Indeed the latter forbidden subspace has dimension at most one. Independent linear forms do not commute, and their images under \(W'\) cannot both lie in \(K[s]\). The other forbidden subspace has dimension at most one as well. Their union cannot cover \(E\). The images of \(\ell,h\) under \(W\) lie in a common coordinate plane since the two affine forms extend to an affine basis. If \(\ini_{i,j}B\) belonged to the indicated algebra, the proposition would give the same membership for \(W(h)=W'(h)\) at the level of its whole initial form. This image has positive active degree and a shorter word, contradicting induction. The retained form may change at every step. No intermediate word is required to fix \(s\).
\end{proof}

Write \(\GE(\R)\) for the group generated by elementary transvections and invertible constant diagonal matrices. It contains the constant invertible matrices by Gaussian elimination. A row has an elementary completion if it is a row of a matrix in this group. Either position may be prescribed. For the following assertion \(B^+\) keeps just the maximum active degree, with no secondary comparison.

\begin{theorem}[Elementary completion of the leading row]\label{thm:row}
If an ordinary tame coordinate \(B\) of positive active degree satisfies \(B^+\in K\langle s,c_r\rangle\) for a primitive row \(r\), then \(r\) completes to a matrix in \(\GE(\R)\).
\end{theorem}
\begin{proof}
Suppose there is no such completion. Each elementary column operation on \(r\) is realized by acting on the entire coordinate \(B\) by a tame change fixing \(s\). Indeed the change with column of images \(M(u,v)^{\mathsf t}\) sends \(c_r\) to \(c_{rM}\). For an elementary matrix it adds a sum of words \(s^k v s^l\) to \(u\), or the analogous expression to \(v\). It and its inverse preserve the active grading. The new coordinate is therefore tame and its top still has the transformed direction. Primitivity and failure of elementary completion are preserved.

Neither entry is zero or a nonzero scalar, since then a primitive row has an elementary completion. For \(r=(a,b)\), let \(a^\circ,b^\circ\) be the highest total forms in \(S,T\). If \(a^\circ\mid b^\circ\), subtract \((b^\circ/a^\circ)a\) from \(b\), and use the symmetric operation in the reverse case. Each step strictly reduces the sum of degrees. Thus we reach a row with neither highest form dividing the other. Relabel the transformed row and the transformed tame coordinate as \(r,B\).

Put \(A=\deg a,\ D=\deg b\), and choose \(i=D,\ j=A\). Then
\[
 \ini_{D,A}(c_r)=a^\circ u+b^\circ v=g(S,T)c_{r_0},
 \qquad g=\gcd(a^\circ,b^\circ),\quad
 r_0=(a^\circ/g,b^\circ/g).
\]
One can take \(g\) homogeneous. Both entries of \(r_0\) have strictly positive total degree and are homogeneous by the two nondivisibilities. Hence they both vanish at the origin, and \(r_0\) is primitive.

Write \(B^+=F(s,c_r)\) with \(F(s,X)\) homogeneous of positive \(X\)-degree \(n\), using \eqref{eq:slots}. Let \(F_*\) be the sum of terms with the largest number of copies of \(s\). Each occurrence of \(X\) contributes at most \(A+D\) to the secondary weight. The component attaining the resulting upper bound is
\[
                F_*(s,g(S,T)c_{r_0}).
\]
It is nonzero. Its all-\(u\) coefficient is the slot encoding of \(F_*\) times \(\prod_{h=1}^n a^\circ(s_{h-1},s_h)\). It consequently equals \(\ini_{D,A}B\) and belongs to \(K\langle s,c_{r_0}\rangle\). Apply Theorem~\ref{thm:weighted} to the full transformed tame word with these fixed weights. This is the required contradiction.
\end{proof}

\begin{remark}
The two weights handle different issues. For instance, the row \((S^2,T)\) admits the choice \(i=1,j=2\) to retain both highest entries in the balancing step above. Even a unimodular row can give a forbidden initial form. For \((1+ST,-S^2)\), the identity \((1+ST)(1-ST)+S^2T^2=1\) proves unimodularity. With \(i=j=0\) its linear polynomial has initial form \(S(Tu-Sv)\). Theorem~\ref{thm:weighted} excludes that polynomial as a tame coordinate. An elementary completion would make it tame, so no such completion exists.
\end{remark}

\section{Applications of the weighted exclusion}\label{sec:examples}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Write \(c=us-sv\) with \((u,v,s)=(x,y,z)\). The map preserves \(c,s\) and has inverse obtained by negating the two increments. The row \((T,-S)\) of \(c\) is primitive and vanishes at the origin. Use \(i=j=0\) in Theorem~\ref{thm:weighted}. The part of \(h\) with most copies of \(X\), and among those the most copies of \(s\), gives a nonzero layer after substitution by \eqref{eq:slots}. After multiplication by \(s\) on either side its secondary degree is positive. Even for \(m=\deg_X h=1\) it therefore dominates the original generator of secondary degree zero. Both initial forms lie in \(K\langle s,c\rangle\), proving the assertion.
\end{proof}

\begin{corollary}[The power family]\label{cor:powers}
For every integer \(m\ge1\), both \(x+z\Delta^m\) and \(y+\Delta^m z\) are wild coordinates.
\end{corollary}
\begin{proof}
Take \(h(X,z)=X^m\) in Theorem~\ref{thm:family}. The case \(m=1\) gives the original example and the cases \(m>1\) answer Problem~1 of \cite{DY2006}.
\end{proof}

\begin{remark}[Comparison with first parts]
There is also a direct connection between the power case and the published first-part criterion. For the first and second coordinates separately apply the respective tame substitutions
\[
 (x,y)\longmapsto
 \begin{cases}
 (x-z^{m+1},\,y-z^{m+1}-1),\\
 (x+1-z^{m+1},\,y-z^{m+1}).
 \end{cases}
\]
Both fix \(z\) and send \(\Delta\) to \(\Delta+z\). Each chosen coordinate becomes the corresponding coordinate with parameter \(H=(X+z)^m-z^m\). It has zero constant part in the active letters and the parameter has nonzero linear part \(\sum_{i=0}^{m-1}z^iXz^{m-1-i}\). Thus the relative criteria of \cite[Corollaries~2.3 and~2.4]{DYTame2007} and the statement of \cite[Theorem~2.9]{DY2007} already suggest a short route to this case. We use neither criterion in the proof. For comparison, with \(h=[X,z]^2\) even replacing \(X\) by \(X+p(z)\) leaves the parameter unchanged, with zero linear part. Here and below \([a,b]=ab-ba\).
\end{remark}

\begin{corollary}\label{cor:star}
Let \(c_*=us+[v,s]\) and \(h_*(X,s)=X[X,s]s-s[X,s]X\). Both
\[
      f_*=u+[s,h_*(c_*,s)],\qquad
      g_*=v+h_*(c_*,s)s
\]
are wild coordinates.
\end{corollary}
\begin{proof}
The two increments preserve \(c_*\) jointly since \([s,h]s+[hs,s]=0\). Thus changing their signs gives the inverse with \(s\) fixed. The row of \(c_*\) is \((T,T-S)\), again primitive and vanishing at the origin. The formal polynomial \([s,h_*(X,s)]\) has coefficient \(-1\) on \(X^2s^3\), and \(h_*(X,s)s\) has coefficient \(1\) on the same word. Both specialize nontrivially by \eqref{eq:slots}. They are homogeneous of active degree two and secondary degree five for \(i=j=0\). They are therefore the full initial forms of the two coordinates. Apply Theorem~\ref{thm:weighted}.
\end{proof}

\section{From a fixed-variable factorization to the given automorphism} \label{sec:factor}

We give the precise generation result used below. Let \(\mathcal B=K(s)*_K K\langle u,v\rangle\). Concretely a word with active letters \(\ell_1,\ldots,\ell_n\) now has coefficients in \(K(s)^{\otimes_K(n+1)}\), with a simple tensor read as \(f_0(s)\ell_1 f_1(s)\cdots\ell_n f_n(s)\). Take the direct sum over all active words, including the empty word, and multiply by concatenation, multiplying the coefficients that meet. This algebra has the free product property because the factors prescribe the value of every such tensor. The polynomial words embed by the slot description. A linear map in the following statement is homogeneous of active degree one on the two moving generators. It fixes the coefficient algebra. We use the term linear automorphism when it is invertible. Its inverse is linear too, by the grading.

\begin{external}[Belov-Kanel and Yu]\label{thm:external}
Every element of \(G_s\) is a finite product of factors of the following types.
\begin{enumerate}
\item A linear automorphism of \(\A\) fixing \(s\).
\item An automorphism of \(\A\) fixing \(s\) obtained by conjugating an elementary change fixing \(s\) by a linear automorphism of \(\mathcal B\) over \(K(s)\).
\end{enumerate}
\end{external}
We use the generation assertion of \cite[Theorem~3.4, p.~945]{BKY2011}, restated in \cite[Theorem~2.2, p.~800]{BKYStable2012}. The second type is polynomial with polynomial inverse, even though the conjugating maps can have rational coefficients. We need no implication from stable tameness to tameness.

\subsection{Polynomial form of the factors}

For \(X=(u,v)^{\mathsf t}\) denote by \(L_M\) the map with image column \(MX\), where \(M\in\GL(\R)\), and by \(\tau_p\) the map with column \(X+p(s)\), \(p\in K[s]^2\). Both fix \(s\). Substitution gives \(L_M L_N=L_{NM}\), since the coefficients are fixed. Thus \(L_M^{-1}=L_{M^{-1}}\). The elementary matrices and invertible diagonal matrices act by relative elementary maps or products of them. In particular \(L_M\in E_s\) for \(M\in\GE(\R)\). Conversely the matrix of any linear automorphism fixing \(s\) is invertible over \(\R\), as can be seen by reading its inverse in the two slots. For primitive \(r\) put
\[
   \Theta_{r,h}(X)=X+r^\perp h(s,c_r),\qquad
   \Theta_{r,h}(s)=s .
\]
The parameter \(h(s,Y)\) is a free polynomial. This map fixes \(c_r\) because \(rr^\perp=0\), and its inverse negates \(h\).

\begin{lemma}\label{lem:packets}
Every \(\phi\in G_s\) has an expression
\begin{equation}\label{eq:product}
 \phi=\Theta_{r_1,h_1}\cdots\Theta_{r_k,h_k}L_M\tau_p
\end{equation}
with primitive \(r_i\), \(r_{i+1}r_i^\perp\ne0\), and nonzero \(h_i\) in which every word has at least two copies of the second letter. The empty list is allowed.
\end{lemma}
\begin{proof}
In the rational free product the coefficient space on a fixed active word of length \(n\) is \(K(s)^{\otimes_K(n+1)}\). It embeds into \(K(s_0,\ldots,s_n)\). Indeed it is the localization of the polynomial slot ring at the nonzero univariate polynomials in the separate slots. A rational linear change acts on each active letter by its matrix at the corresponding adjacent pair of slots. A linear operator on the whole expression acts at the two exterior slots. This follows by concatenating words and multiplying coefficients meeting in a slot.

Consider one conjugate \(L_N e L_N^{-1}\) in the cited factorization, with \(e\) retaining \(v\), after an interchange if necessary. The retained row \(e_2^{\mathsf t}N\), where \(e_i\) are the standard columns, is a nonzero row over \(K(S,T)\). Clear its denominators and divide out a common polynomial factor to write
\[
 e_2^{\mathsf t}N=\alpha r,\qquad
 N^{-1} e_1=\beta r^\perp
 \quad(\alpha,\beta\in K(S,T)^\times).
\]
The second equality follows because the column is nonzero and annihilated by the first row displayed. Here \(r=(a,b)\) is primitive. For \(e(u)=\lambda u+P(s,v)\) the increment column of its conjugate is
\[
  (N^{-1}e_1)\,L_N\big((\lambda-1)u+P(s,v)\big).
\]
In particular, writing \(E_n\) for the coefficient of the degree \(n\) part of \(P\), we have in degrees \(n\ge2\) the following column for each active word \(\ell_1\cdots\ell_n\),
\begin{equation}\label{eq:rational}
 H_n(s_0,\ldots,s_n)\,r^\perp(s_0,s_n)
                \prod_{j=1}^n r_{\ell_j}(s_{j-1},s_j),
\end{equation}
where
\[
 H_n=\beta(s_0,s_n)E_n(s_0,\ldots,s_n)
              \prod_{j=1}^n\alpha(s_{j-1},s_j).
\]
This calculation takes place in the fraction field of the slot ring. It uses only pairs of distinct slots.

Every entry of \eqref{eq:rational} is polynomial. For any irreducible factor of a proposed denominator, choose at each position a row entry not divisible by it, and do the same for the exterior column. This is possible by coprimeness in each pair of distinct slot variables. The resulting product is not divisible by the proposed factor. Consequently \(H_n\) is polynomial for every \(n\ge2\). Decoding gives the nonlinear increment \(r^\perp h(s,c_r)\) with a polynomial parameter. There has been no diagonal evaluation of a rational function.

Read the constant term \(p(s)\) directly from the given polynomial factor and remove it by right composition with \(\tau_{-p}\). For the resulting map \(g\) the projection \(\pi\) setting \(u=v=0\) satisfies \(\pi g=\pi\). Composing on the right with \(g^{-1}\) gives \(\pi g^{-1}=\pi\). Thus the automorphism and its inverse preserve \(I=(u,v)\), and the induced maps on \(I/I^2\) give mutually inverse matrices over \(\R\). Write \(M\in\GL(\R)\) for the first active part of \(g\). The linear increment is killed by \(r\), since it too is in the direction of the first column of \(N^{-1}\). Thus \(rM=r\) and \(Mr^\perp=(\det M)r^\perp\). This gives the centered factor as \(\Theta_{r,h/\det M}L_M\), with zero nonlinear terms omitted. The determinant is a nonzero scalar.

For products use \(\tau_p g=(\tau_p g\tau_{-g(p)})\tau_{g(p)}\), with \(g(p)\) the active images evaluated at the polynomial section \(p\). For a linear map the centered map is unchanged. For \(r=(a,b)\) write \(rp=a(s,s)p_1(s)+b(s,s)p_2(s)\). For a factor \(\Theta_{r,h}\) the centered parameter becomes
\[
             h(s,Y+rp)-h(s,rp).
\]
Its degree-one part produces a linear map with matrix \(I_2+r^\perp d r\), \(d\in\R\), and commutes with the higher part, since both fix the same row. Thus all translations can be passed to the right. To move linear factors to the right use the substitution identity
\[
       L_M\Theta_{r,h}L_M^{-1}
                   =\Theta_{rM,h/\det M}.
\]
Indeed \(M^{-1}r^\perp=(rM)^\perp/\det M\), and the substitution in the retained letter sends \(c_r\) to \(c_{rM}\). The row \(rM\) is primitive because \(M^{-1}\) is polynomial. Proportional primitive rows differ by a nonzero scalar by unique factorization. After absorbing this scalar inside and outside the parameter, consecutive proportional factors combine by addition. Dropping zero factors gives \eqref{eq:product}. Indeed if \(r'=\lambda r\) the replacement parameter for \(\Theta_{r',h}\) in direction \(r\) is \(\lambda h(s,\lambda Y)\). Each combination shortens the list. The remaining neighboring directions have nonzero determinant.
\end{proof}

\subsection{Reading and removing the first row}

\begin{lemma}\label{lem:head}
Let \(Q\) be one of the moving images in \eqref{eq:product} and \(q\) the corresponding row of \(M\). For computing \(Q\) alone, omit the last factor \(\Theta_{r_k,h_k}\) if \(qr_k^\perp=0\), and repeat as necessary. If the remaining list is nonempty, its first row \(r_1\) satisfies
\[
            Q^+\in K\langle s,c_{r_1}\rangle,\qquad
            \deg_{\rm act} Q=\prod_i \deg_Y h_i>0,
\]
where the product runs over the remaining list. For the empty list \(Q^+=c_q\).
\end{lemma}
\begin{proof}
Let \(X_i\) denote the image column under the first \(i\) factors \(\Theta\), so the full coordinate is \(qX_k+p_j(s)\) for the selected index \(j\). Starting from \(X_0=X\), we have
\[
 X_i=X_{i-1}+r_i^\perp h_i(s,r_iX_{i-1}).
\]
These recurrences use the stated composition convention. For a vector we take the maximum component degree and keep that layer in both entries, allowing zero in one. The first invariant \(r_1X_0\) has degree one. For any nonzero homogeneous active layer \(U\) of degree \(d>0\), a nonzero operator multiplies each coefficient by the same nonzero polynomial at slots \(0,d\), so cannot kill it. Also substitution of \(U\) in a nonzero homogeneous parameter of second-letter degree \(n\) gives a nonzero layer of degree \(nd\). Choose a length-\(d\) word of nonzero coefficient in \(U\) and repeat it \(n\) times. The coefficient is the parameter encoding at slots \(0,d,\ldots,nd\) times the product of the chosen word coefficients on the consecutive blocks of \(d\) slots between these boundaries. This product is nonzero.

It follows inductively that the top vector of \(X_i\) is \(r_i^\perp H_i\) with \(H_i\ne0\) in \(K\langle s,c_{r_1}\rangle\) of degree \(\prod_{j\le i}\deg_Y h_j\). Indeed the next invariant acts on this top by the nonzero operator \(r_{i+1}r_i^\perp\), and the next nonlinear degree is at least two, so the new term strictly dominates the old vector. The terminal row either ignores a last increment exactly or acts by a nonzero operator on its top. The translation adds only degree zero. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By interchanging the active source letters take \(Q=\phi(v)\) to be tame. The interchange is in \(E_s\) by constant elimination. Apply Lemmas~\ref{lem:packets} and~\ref{lem:head}. First set aside the suffix omitted in Lemma~\ref{lem:head}. This leaves the very same polynomial \(Q\), so also its tame witness. For a nonempty remaining list the terminal row acts nontrivially on its last increment. This property persists on deleting factors from the front until the list is empty. In the nonempty case Theorem~\ref{thm:row} completes the first row to a matrix \(N\in\GE(\R)\), with that row placed second. The map \(L_N\) is a product of elementary changes fixing \(s\). Conjugating the elementary change
\[
           u\longmapsto u+(\det N) h_1(s,v)
\]
by \(L_N\) gives precisely \(\Theta_{r_1,h_1}\), since \(N^{-1}(1,0)^{\mathsf t}=r_1^\perp/\det N\). The inverse of this conjugate acts on \(Q\) by ordinary tame left action, so the result is still an individually tame coordinate. It is represented by the same expression with its first factor removed. Continue until the visible list is empty. Its length decreases at every step, independently of the lengths of all witness words.

Theorem~\ref{thm:row} applied to the remaining coordinate gives an elementary completion of the primitive terminal row \(q\). Put this row second in \(N_0\in\GE(\R)\). Then
\[
              MN_0^{-1}=
               \begin{pmatrix}\lambda&f\\0&1\end{pmatrix},
               \qquad \lambda\in K^\times,\quad f\in\R ,
\]
so \(M\in\GE(\R)\). Each terminal factor ignored earlier has primitive row proportional to \(q\), hence a scalar multiple of \(q\), and is a relative tame conjugate by the same construction. Restoring all factors and the translation proves \(\phi\in E_s\) for the given automorphism itself. Since \(E_s\subseteq \mathcal T\cap G_s\) and a tame automorphism has tame coordinates, equality follows.
\end{proof}

\begin{corollary}[Two different fixed generators]
Let \(s\ne u\) be generators and let \(\nu\in G_s,\ \xi\in G_u\). If \(\nu\xi^{-1}\in\mathcal T\), then \(\nu\in E_s\) and \(\xi\in E_u\).
\end{corollary}
\begin{proof}
The tame product sends \(u\) to \(\nu(u)\). Thus Theorem~\ref{thm:main} gives \(\nu\in E_s\). Now \(\xi=(\nu\xi^{-1})^{-1}\nu\) is tame and fixes \(u\). Apply the intersection equality with \(u\) in place of \(s\).
\end{proof}

\end{document}